\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Geometric coniveau after adjoining an elliptic curve},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbf Q_\ell}
\newcommand{\Z}{\mathbf Z_\ell}
\newcommand{\Lam}{\Lambda}

\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\EE}{\mathcal E}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}
\title{Geometric coniveau after adjoining an elliptic curve}
\author{Christopher D. Long}
\date{29 December 2026, revised 31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $X$ be smooth and projective over an algebraically closed field $k$ and $E$ an elliptic curve over $\overline{k(t)}$ with $j(E)=t$. Given a support on $X\times E$, we recover a support on $X$ for any prescribed contraction in elliptic degree one. Codimension does not decrease and the degree is at most the degree over the generic point of $E$. For a product with a primitive vector this bound is optimal. The proof uses a single node of a polygonal degeneration and works with finite, integral and rational $\ell$-adic coefficients away from the characteristic. One support of the same degree bound works for all contractions and all such primes simultaneously with rational $\ell$-adic coefficients. For integral and finite coefficients a common multiplier suffices, with square at most the size of the Galois orbit of the support. In addition we give finite-precision tests for rational algebraicity. For a fixed curve we prove a separate rational formula on the Tate subspace.
\end{abstract}

\section{The degree of a support}
Write $H^i$ for geometric \'etale cohomology. Fix a prime $\ell$ invertible in the ground field and take $\Lam=R_a=\mathbf Z/\ell^a$ for $a\ge1$, or $\Lam=\Z$ or $\Q$. For a closed set $Z$ in a smooth projective variety $Y$, write
\[
 K_Z^i(Y)=\ker\big(H^i(Y,\Lam)\to H^i(Y\setminus Z,\Lam)\big),
 \qquad N^cH^i(Y,\Lam)=\bigcup_{\codim Z\ge c}K_Z^i(Y).
\]
We use geometric supports, with the empty support allowed. Finite unions make the union a submodule. Integral support means that one closed set works integrally.

Let $k$ be algebraically closed, $X/k$ smooth projective of pure dimension $d$, $t$ an indeterminate, $\Omega=\overline{k(t)}$ and $E/\Omega$ an elliptic curve with $j(E)=t$. Put $Y=X_\Omega\times E$ and $U=H^1(E,\Lam)$. We identify cohomology of $X$ with that of $X_\Omega$. Since the cohomology of $E$ is free, the K\"unneth formula has no Tor terms. For $\varphi\in U^\vee$ write
\[
 C_\varphi:H^{i+1}(Y,\Lam)\longrightarrow H^i(X,\Lam)
\]
for projection to elliptic degree one followed by $1\otimes\varphi$.

Fix a very ample bundle $L$ on $X$. The total degree of a reduced set is the sum of the degrees of its irreducible components, each in its own dimension. For reduced $Z\subset Y$ write $h(Z)$ for the sum of the $L$-degrees of the generic fibres of its components dominating $E$. We use fundamental cycles, retaining multiplicities after geometric base change. Components above points contribute zero.

\begin{theorem}\label{generic}
Let $Z\subset Y$ be reduced of codimension at least $c$. For each $\varphi\in U^\vee$ there is a reduced closed set $D_\varphi\subset X$ with
\begin{equation}\label{bound}
 \codim_X D_\varphi\ge c,\qquad
 \deg_L D_\varphi\le h(Z),\qquad
 C_\varphi K_Z^{i+1}(Y)\subseteq K_{D_\varphi}^i(X)
\end{equation}
for all $i\ge0$. In particular
\begin{equation}\label{formula}
 N^cH^{i+1}(Y,\Lam)\cap(H^i(X,\Lam)\otimes U)
   = N^cH^i(X,\Lam)\otimes U .
\end{equation}
\end{theorem}

The estimate is sharp. For $b\in H^i(X,\Lam)$ and $u$ part of a basis of $U$, the least $h(Z)$ supporting $b\otimes u$ in codimension at least $c$ equals the least degree supporting $b$ in that codimension, with empty minima interpreted as $+\infty$.

All these statements allow twists from $X$. The set in \eqref{bound} may depend on the functional. Theorem~\ref{one} gives one support for every functional at once, at the cost of a controlled multiplier for integral and finite coefficients. In particular a prescribed coefficient of a sum of tensors costs no more than a pure tensor. A union of supports obtained by subtracting two Galois conjugates would generally lose this estimate. We instead use the finite orbit of the closed set to choose a model before choosing a Galois element.

The independence of $j$ matters. If $X=E_0$ is an elliptic curve over $k$, the diagonal on $E_0^2$ minus its two coordinate fibres gives a nonzero class of coniveau one in $H^1\otimes H^1$ after trivializing the twist. Yet $N^1H^1(E_0)=0$ by purity.

\subsection{Relation to earlier product theorems}
Gabber's method \cite{Gab}, in the form of Colliot-Th\'el\`ene \cite[Theorem 1.1]{CT}, detects nonvanishing at the generic point after taking a product with an elliptic curve. Schoen \cite[Lemma 2.7]{Schoen} uses multiplicative fibres in the study of exterior products of cycles. Kok \cite[Theorems 1.4 and 1.6]{Kok} uses refined unramified cohomology in a related specialization problem for products with hypersurfaces.

There is a closer antecedent for \eqref{formula}. For finite coefficients and $c\ge1$, let $F_jV$ denote the points of codimension at most $j$ of a smooth variety $V$, with cohomology taken over open neighbourhoods. By definition,
\[
 H^i(V)/N^c \ \hookrightarrow\
 H^i_{c-1,\mathrm{nr}}(V)
 =\im\big(H^i(F_cV)\to H^i(F_{c-1}V)\big).
\]
Indeed the kernel of restriction to $F_{c-1}V$ consists precisely of classes vanishing off a closed set of codimension at least $c$.

Apply Alexandrou and Zhou \cite[Theorem 4.3, map $\Lambda_2$, Remark 4.4 and proof of Theorem 6.2]{AZ} with their $d=1$, $r=c-1$ and $n=\ell^a$. One may trivialize twists over $k$. Take the free line generated by a primitive $u$ under their identification $\CH^1(E,1;R_a)\simeq H^1(E,R_a(1))$. Their elliptic construction supplies the required degeneration for a dual of this generator. On global classes the exterior product of their Lemma 3.1 is ordinary exterior cup product, by taking the open sets to be the whole varieties. Thus $b\otimes u$ of coniveau $c$ forces the image of $b$ in the displayed refined group to vanish. For a sum $b_1\otimes e_1+b_2\otimes e_2$, subtract the original from its two elementary shear conjugates, available by the monodromy argument in Section~\ref{monodromy}. This isolates $b_2\otimes e_1$ and $b_1\otimes e_2$. Products give the converse, and $c=0$ is immediate.

We therefore regard the finite-coefficient equality as a consequence of earlier work. That deduction gives no degree estimate for a prescribed support. Nor does levelwise existence alone supply one support at all levels. We prove \eqref{bound} independently below, including for integral coefficients.

\section{Specializing a support to a node}
Work over a complete discrete valuation ring $R$ with algebraically closed residue field $k$, fraction field $F$, and uniformizer $\pi$. Let $\mathcal X/R$ be smooth projective of pure relative dimension $d$ with relatively very ample $L$. Let $\EE/R$ be the minimal regular model of a split multiplicative elliptic curve with special fibre a polygon of $n\ge3$ rational curves. Assume $\ell$ invertible in $R$. A totally ramified extension of degree $e$ replaces $I_n$ by $I_{en}$ on the new minimal regular model \cite{Sil}. In each new model take the closure afresh.

\newpage
\begin{lemma}\label{avoid}
Let $Z$ be a nonempty reduced closed set in $\mathcal X_F\times\EE_F$ with irreducible components $Z_i$ of dimensions $m_i$. Put
\[
 D=\sum_i\int_{Z_i}c_1(L)^{m_i},\qquad
 h=\sum_{Z_i\text{ dominating }\EE_F}\deg_L (Z_i)_{\eta_{\EE_F}},
\]
where $L$ is pulled back from $\mathcal X$. Call a node bad if a whole component of the special fibre of the closure of some $Z_i$ maps to it. There are at most $D$ bad nodes. At any other node $z$, the reduced slice of the closure in $\mathcal X_k\times\{z\}$ has total degree at most $h$ and codimension in $\mathcal X_k$ at least $\codim Z$ in the generic product.
\end{lemma}
\begin{proof}
Take the schematic closure of each integral $Z_i$, denoted by $M_i$. It is flat over $R$ since its local rings are torsion-free over the valuation ring. Its special fibre is pure of dimension $m_i$ on underlying components by the dimension formula and the principal ideal theorem. The top intersection of the pullback of $L$ is constant on fibres by specialization of intersections \cite[Ch.~20]{Ful}. All contributions are nonnegative by nefness. A component lying over one node is a subvariety of $\mathcal X_k$ and contributes at least one. This proves the count.

Fix a remaining node $z$ and one adjacent component $P$ of the polygon. Every point of $M_i$ over $z$ lies on a component over $P$ dominating $P$. Indeed $P$ is an effective Cartier divisor on the regular surface $\EE$. Since the generic point of $M_i$ lies over the generic point of the trait, this divisor pulls back to an effective Cartier divisor. Its support, when nonempty, has pure dimension $m_i$. Any such component is also a component of the special fibre, by dimension. Any component through the given point contracted to a point would be a forbidden component over $z$. For $m_i=0$ the slice is therefore empty. If $Z_i$ is vertical over a closed point of $\EE_F$, its image closure in $\EE$ is finite over $R$ by properness and dimension, and it too misses $z$.

Restrict now to a dominant $Z_i$. For each reduced special-fibre component $B$ dominating $P$ the morphism $B\to P$ is flat since $P$ is a smooth curve. Its fibre at $z$ has dimension $m_i-1$ and degree equal to its general fibre degree. To sum these degrees, choose a general smooth $k$-point of $P$ avoiding contracted components and both nodes on $P$. Lift it to a section of $\EE/R$ by Hensel's lemma. Its image is Cartier and meets $P$ once, transversally. Intersect $M_i$ with this divisor and $m_i-1$ copies of $c_1(L)$. If $\mu_B$ denotes the multiplicity of $B$ in the special fibre of $M_i$, constancy of intersection numbers gives
\[
 \sum_{B\to P\ {\rm dominant}}\mu_B\deg_L B_z
     = \deg_L (Z_i)_{\eta_{\EE_F}}.
\]
Indeed on the special fibre the section meets only the indicated components and cuts a fibre of the same degree as $B_z$. On the generic fibre it cuts a fibre of the flat morphism $Z_i\to\EE_F$. Dropping multiplicities and repetitions can only decrease the sum. Every irreducible component of the reduced slice for $M_i$ is a component of one of these fibres, since the fibres cover the slice and lie in it. Finally $d-(m_i-1)=d+1-m_i$, as required.
\end{proof}

\section{Restriction of nearby cycles}
We give the details with finite coefficients first. Denote geometric nearby cycles by $R\Psi$, forgetting inertia when taking ordinary cohomology. For a node $z$ there is a map
\[
 \rho_z:H^1(\EE_{\bar F},\Lam)\longrightarrow
 (R^1\Psi_{\EE}\Lam)_z\simeq\Lam(-1).
\]
\begin{lemma}\label{node}
Each $\rho_z$ is onto. For classes on $\mathcal X_{\bar F}\times\EE_{\bar F}$ supported on $Z$, contraction of the elliptic degree-one component with $\rho_z$ is supported on the slice of the closure over $z$, after smooth proper specialization on $\mathcal X$.
\end{lemma}
\begin{proof}
We recall the local computation to include small characteristics. At a node the \'etale local model is $xy=\pi$. Compactify this chart as the conic $xy=\pi w^2$ in the projective plane. Vanishing cycles are supported at its unique node by smooth base change. In the specialization sequence the map on $H^0$ is an isomorphism, both $H^1$ groups vanish, and the map on $H^2$ is addition $\Lam(-1)^2\to\Lam(-1)$, as seen using sections meeting the two lines away from their intersection. Proper base change and the nearby-cycle triangle \cite[Exp.~XIII]{SGA} thus give $R^0\Psi=\Lam$, $R^1\Psi_z=\Lam(-1)$ and no higher stalks. This calculation commutes with reduction of coefficients.

On the polygon the start of the nearby-cycle exact sequence is
\[
 0\to H^1(\EE_k,\Lam)\to H^1(\EE_{\bar F},\Lam)
 \xrightarrow{(\rho_z)_z}\bigoplus_z\Lam(-1).
\]
The normalization sequence gives $H^1(\EE_k,\Lam)=\Lam$ from the cycle graph. Modulo $\ell$ some coordinate must therefore be nonzero. Translations by $F$-points act transitively on the nodes. Indeed the split component group is cyclic of order $n$, each component has a smooth section, and translations extend to the minimal regular model \cite{Sil}. For $n\ge3$ the edges are determined by adjacent vertices. This gives surjectivity at every node modulo $\ell$ and hence at every finite level since $H^1$ of the generic elliptic curve reduces surjectively. No division by $n$ is needed.

Put $\mathcal Y=\mathcal X\times_R\EE$, with projection $q$ to $\EE$. For the inclusion $j_z:\mathcal X_k\to\mathcal Y_k$ use the composite
\[
\begin{split}
 H^{i+1}(\mathcal Y_{\bar F},\Lam)
 &\simeq \mathbb H^{i+1}(\mathcal Y_k,R\Psi_{\mathcal Y}\Lam)
 \longrightarrow \mathbb H^{i+1}(\mathcal X_k,j_z^*R\Psi_{\mathcal Y}\Lam)\\
 &\longrightarrow H^i(\mathcal X_k,\Lam(-1)).
\end{split}
\]
Here $R\Psi_{\mathcal Y}\Lam=q_k^*R\Psi_{\EE}\Lam$ by smooth base change. The last map comes from the canonical truncation $R\Psi\to (R^1\Psi)[-1]$, since higher stalks vanish. To see the action on products, lift a class on $\mathcal X_{\bar F}$ to $\mathcal X$ by smooth proper base change over the strictly henselian trait. The specialization map is a module map for cup product by this lift, by the projection formula. On the slice it acts by its special value. A class from $\EE_{\bar F}$ restricts through the cohomology of the stalk at $z$, by functoriality of pullback. With the $\mathcal X$ factor written first, the map therefore contracts degree one by $\rho_z$, killing degrees zero and two (the stalk has no $H^2$). If the original restriction to the generic complement vanishes, naturality for the open complement of the closure makes the nearby class zero there on the special fibre. Restriction and truncation preserve that vanishing. More precisely, on the open we use the natural map from geometric generic cohomology to cohomology of nearby cycles, with no need for it to be an isomorphism.

The compatible stalk generators can be fixed by the two ordered branches in the conic calculation. For a supported integral class the same slice works at every finite level. Inverse limits therefore give the integral assertion. For a rational class clear denominators and then kill the torsion of its integral restriction on the fixed generic complement by a further power of $\ell$. This is possible by finite generation. Divide back after applying the integral assertion. At every fixed open in question the finite-coefficient cohomology groups are finite, so the inverse systems have vanishing derived limit in degree one.
\end{proof}

\newpage
\section{Prescribing the contraction}\label{monodromy}
\begin{proof}[Proof of Theorem~\ref{generic}]
Choose an auxiliary full level $M\ge3$ prime to $\ell$ and invertible in $k$, with fixed Weil pairing. Over the modular function field the image on integral $H^1$ contains $\mathrm{SL}_2(\Z)$. Indeed adding symplectic level $\ell^a$ gives a connected cover with deck group $\mathrm{SL}_2(\mathbf Z/\ell^a)$ by geometric connectedness at level $M\ell^a$ and the Chinese remainder theorem \cite[Corollary 10.9.2]{KM}. Pass to the limit by compactness. This function field is finite over $k(t)$ and we identify the universal geometric fibre with $E$. All classes from $X$ are fixed.
Write $F_0$ for this field and $G=\operatorname{Aut}(\Omega/F_0)$. If $Z$ is empty there is nothing to prove. Otherwise its orbit $\mathcal O$ under $G$ is finite, since finitely many equations define it over a finite extension. This also holds for inseparable fields of definition. All members have the same $h$ and the same intersection number $D$ of Lemma~\ref{avoid}, since $L$ comes from $k$.

Complete at a pole of $j$ and extend the chosen embedding of $F_0$ to an embedding of $\Omega$ in an algebraic closure of the completion. Take a finite extension of the completion over which the curve has split multiplicative reduction and every geometric component of every member of $\mathcal O$ is defined. Potential multiplicative reduction follows from the pole of $j$ \cite[Ch.~V]{Sil}. Only finitely many additional coefficients are needed to define the components. All the components can be taken geometrically integral by descent from the algebraic closure. Geometric cohomology, including that of the open complements, is unchanged by algebraically closed field extension. Use the constant model for $X$. Increase the ramification until the regular polygon has $n>\max\{2,|\mathcal O|D\}$ components. The numbers on the right were computed on generic fibres and are unchanged. Taking fresh closures, Lemma~\ref{avoid} gives a single node $z$ good for every member of $\mathcal O$.

Trivialize the twist and let $\rho$ be the integral row at $z$. It is primitive by Lemma~\ref{node}. Every functional in the theorem is a scalar times a primitive integral row, after reduction or extension of scalars as appropriate. This includes the zero functional. A primitive row can be completed to a determinant-one matrix over $\Z$, so by full monodromy we may write
\[
             \varphi=\lambda\,\rho g,\qquad g\in G,
\]
where $g$ denotes also its matrix on column vectors in elliptic cohomology. We use the original global group here. The element need not preserve the valuation or the chosen field of definition of $Z$.

For every $\xi\in K_Z^{i+1}(Y)$ the class $g\xi$ is supported on $gZ$. Its contraction by $\rho$ is supported on the reduced slice of the closure of $gZ$ at $z$. This slice has codimension at least $c$ and degree at most $h(Z)$. Since $G$ fixes the cohomology of $X$, we have $C_\varphi\xi=\lambda C_\rho(g\xi)$. Thus the same slice works for every such $\xi$ and every $i$, proving \eqref{bound}. For \eqref{formula} apply the two coordinate functionals and use products for the reverse inclusion. Finally take $\varphi(u)=1$ for a basis vector $u$. Conversely a support $D'$ on $X$ gives $D'_\Omega\times E$ of generic fibre degree $\deg_L D'$. This proves equality of minima.
\end{proof}

\section{The fixed curve and the Tate problem}\label{curves}
Let $K$ be finitely generated over its prime field, $X/K$ smooth projective of pure dimension $d$ and $C/K$ a smooth projective geometrically connected curve of positive genus. We now use the classical description of deepest odd coniveau, independently of Theorem~\ref{generic}. For related abelian realizations see \cite{ACMV}. Take $0\le r\le d$, $\Lam=\Q$, $U=H^1(C)$, and write
\[
 V=H^{2r}(X,\Q(r)),\qquad T=V^{G_K},\qquad
 A=\im\big(\CH^r(X)\otimes\Q\to V\big).
\]
\begin{theorem}\label{fixed}
For every such $C$,
\[
 N^rH^{2r+1}(X\times C,\Q(r))\cap(T\otimes U)=A\otimes U .
\]
In particular for $\alpha\in T$ and any nonzero $u\in U$, the class $\alpha\otimes u$ has coniveau at least $r$ exactly when $\alpha\in A$.
\end{theorem}

\begin{proof}
Products give the inclusion from right to left. Write $B$ for the intersection and $N$ for the coniveau space. By Scavia--Suzuki \cite[Lemmas 2.4--2.5]{SS}, applied over $\bar K$ with their index $r+1$ and then untwisted by one, there is a surjection
\[
 \Gamma:\bigoplus_j H^1(C_j)\longrightarrow N
\]
given by cycles of codimension $r+1$ on $C_j\times X\times C$. A cycle of codimension $r+1$ from a curve shifts degree by $2r$ and twist by $r$. Only finitely many images are needed by finite dimensionality. Descend the curves, cycles and auxiliary base points to a common finite extension $L/K$, allowing inseparability. Restrict Galois actions to $G_L$.

Suppose $B$ has nonzero image in $(T/A)\otimes U$. A functional $\lambda$ on $T$ killing $A$ makes $(\lambda\otimes1)B=W\subset U$ nonzero. We use semisimplicity and the homomorphism theorem for abelian varieties over finitely generated fields (Weil, Tate, Zarhin, Mori and Faltings, as recalled in \cite[pp.~1--2]{Zar}). Thus the surjection $B\to W$ has an equivariant section $s$ and $U$ has an equivariant projection $p$ onto $W$. Indeed $B$ is a submodule of a sum of copies of $U$, since $T$ is trivial as a representation. Viewing $B$ inside $N$, the map $f=sp:U\to N$ lifts equivariantly through $\Gamma$ because the surjection from the semisimple $G_L$-module $\bigoplus_j H^1(C_j)$ splits. In particular $(\lambda\otimes1)f$ is the idempotent $U\to W\hookrightarrow U$.

The homomorphism theorem for Jacobians realizes the lifts by divisor correspondences with $\Q$ coefficients. Indeed the Picard description of divisors on a product of pointed curves realizes homomorphisms of their Jacobians, using the principal polarizations and the appropriate transpose. Composition gives a class of a cycle on $C\times X\times C$ inducing $f$. Apply the algebraic projector
$\pi_1=\Delta_C-[o]\times C-C\times[o]$ on both curve factors, using an $L$-point $o$. This leaves the map on $U$ unchanged since its values already lie in degree one on the target curve. The resulting class lies in $(U\otimes V\otimes U)(1)$.
The pairing $U\otimes U\to\Q(-1)$ cancels the extra twist. Pull back to the diagonal of the two curve factors and integrate over $C$. Writing the tensors as $b_j\otimes v_j\otimes c_j$ with the twist understood, the action and the resulting class are
\[
 f(a)=\sum_j\left(\int_C a b_j\right)v_j\otimes c_j,
 \qquad \sum_j v_j\int_C b_j c_j=-\Tr_U(f)\in V .
\]
Indeed the trace of the rank-one operator $a\mapsto(\int_C a b_j)c_j$ is $\int_C c_j b_j$, giving the minus sign. The class is algebraic over $L$ and belongs to $T$ since $f$ takes values in $T\otimes U$. Under pushforward to $K$ its class becomes the sum over embeddings of $L$ into $\bar K$, weighted by the inseparable degree. Each term is the same invariant class. Division by $[L:K]$ thus puts it in $A$. But applying $\lambda$ gives $-\dim W\ne0$, a contradiction.
\end{proof}

Theorem~\ref{fixed} needs no semisimplicity of $V$. An abstract copy of $H^1(C)$ would be insufficient since $u\mapsto\alpha\otimes u$ already exists for every invariant $\alpha$.

\section{Finite precision and the remaining arithmetic assertion}
Let $X/K$ be as in Section~\ref{curves}, take $k=\bar K$, and use the independent generic $E$ of Theorem~\ref{generic}. Set
\[
 H=H^{2r}(X_k,\Z(r)),\quad
 B=\im\big(\CH^r(X_k)\otimes\Z\to H\big),\quad M_X=H/B.
\]
For $b\in H$ and any primitive $u_a\in H^1(E,R_a)$ let $\ell^{s_a}$ be the order of
\[
 (b\bmod\ell^a)\otimes u_a
 \quad\text{in}\quad
 H^{2r+1}(X_\Omega\times E,R_a(r))/N^r.
\]
The order of zero is one.
\begin{theorem}\label{precision}
The order $\ell^{s_a}$ is exactly that of $\bar b$ in $M_X/\ell^a M_X$. Consequently either $s_a$ stays bounded, or $s_a=a-v$ for all sufficiently large $a$ and a fixed integer $v\ge0$. If $b\otimes1$ is $G_K$-invariant then the first case is equivalent to rational algebraicity over $K$.
\end{theorem}
\begin{proof}
In degree $2r$ the coniveau $r$ subgroup with finite coefficients is the span of geometric codimension-$r$ cycles. Remove singularities and intersections of the top components of a support together with its higher-codimension components. The removed locus has codimension at least $r+1$, so its supported cohomology vanishes below $2r+2$ by stratification and purity. On the smooth disjoint remaining supports purity gives one generator per component. Their images are restrictions of the corresponding global cycle classes, and restriction in degree $2r$ across the removed locus is injective. This proves the assertion, and these generators lift to integral cycle classes. The coefficient sequence injects $H/\ell^aH$ into $H^{2r}(X_k,R_a(r))$. The image of $B$ in this injected module is exactly the finite cycle span, so the kernel on $H$ after dividing out coniveau is $B+\ell^aH$. Theorem~\ref{generic} now gives the order formula since $u_a$ is part of a basis. Write the finitely generated $\Z$-module $M_X$ as a free part plus finite torsion. If the free component of $\bar b$ is nonzero, $v$ is its minimum coordinate valuation. Otherwise torsion bounds all the orders. For invariant rational classes finite descent and averaging as in Section~\ref{curves} identify geometric algebraicity with algebraicity over $K$.
\end{proof}

Call a pair $(a,b_a)$ with $0\le b_a<a$ successful if multiplying the test tensor by $\ell^{b_a}$ puts it in $N^r$, equivalently $s_a\le b_a$. For invariant rational image, algebraicity is equivalent to success with $a-b_a$ unbounded. The supports may vary without a degree bound across precisions. This does not follow just from the existence of a weight-one realization.

\begin{corollary}\label{dense}
In the preceding test one may replace success at a fixed precision $a$ and multiplier $\ell^{b_a}$ on the generic elliptic curve by the following condition over $k$. For infinitely many distinct $j\in k$, the product of $\ell^{b_a}(b\bmod\ell^a)$ with some primitive vector on an elliptic curve $E_j$ of invariant $j$ has a support of codimension at least $r$ cut out on $X_k\times E_j$ by equations of bounded degree in the Segre embedding from $L$ and $3[0]$. The bound may depend on $a$.
\end{corollary}
\begin{proof}
We test existence on every geometric fibre at once. Work on the modular curve above, locally trivializing the projective embedding. With a fixed degree bound, spaces of tuples of forms parameterize the supports (use at most the dimension of the space of forms in each degree). For smaller collections pad the tuples with zero forms. The fibre dimension bound is open by properness. Include a primitive vector using the finite \'etale scheme of such vectors. Vanishing of the restriction to the open complement is constructible. Indeed by finite-coefficient Poincar\'e duality it is equivalent to the vanishing of the pairing of the given class with compactly supported cohomology of the complement in complementary degree. Extension by zero to the smooth proper family, cup product, and trace give a morphism of constructible sheaves commuting with fibre evaluation \cite{SGA4}. Explicitly, for the open immersion $j:V\hookrightarrow Y'$ in a geometric fibre of dimension $m=d+1$, test a class $\eta$ of degree $2r+1$ and twist $r$ against
\[
 H_c^{2m-2r-1}(V,R_a(m-r))\longrightarrow R_a,\qquad
 v\longmapsto\operatorname{tr}_{Y'}(\eta\cup j_!v).
\]
This pairs $j^*\eta$ with $v$. The finite ring $R_a$ is self-injective and a cogenerator on finite modules, so duality detects zero even for nonfree cohomology. Stratify to make the sheaves locally constant. On each connected stratum the pairing against the specified section is a map of local systems and its vanishing is constant. Chevalley's theorem now gives a constructible image in the $j$-line. Such an image contains the generic point exactly when it contains infinitely many closed points. A nonempty finite type fibre over the generic point has a point over $\Omega$. Conversely every generic support has some finite equation bound, so this gives both implications.
\end{proof}

\begin{theorem}\label{spread}
Let $S$ be a normal integral finite type model of $K$ over its prime ring with $\ell$ invertible, and suppose $X$ has a smooth projective model over $S$ with a projective embedding. Let $b\in H$ be invariant. Rational algebraicity of $b$ over $K$ is equivalent to the following finite-field condition.

For pairs of integers $0\le q<a$ with $a-q$ unbounded there is a bound $D_{a,q}$ and a Zariski dense set of closed points $(s,j)$ of $\mathbf A^1_S$ at which
\[
 \ell^q (b_s\bmod\ell^a)\otimes u_{s,j}
 \quad\text{has a support of codimension at least }r
\]
cut out by equations of degrees at most $D_{a,q}$ as above. Here $b_s$ denotes specialization, the curves have $j$-invariant given by the second coordinate, and the primitive vectors and supports are geometric. The dense sets may vary with the pair.
\end{theorem}
\begin{proof}
At each fixed precision the invariant defines a section of the smooth proper higher direct image since $G_K$ surjects onto $\pi_1(S)$. Use the parameter space of general Weierstrass equations with coefficients $a_1,a_2,a_3,a_4,a_6$ and discriminant inverted. It maps onto the $j$-line in every characteristic and has the plane cubic embedding. The constructibility proof of Corollary~\ref{dense} applies over this parameter space and then by projection over $\mathbf A^1_S$. A dense constructible set contains the generic point, and conversely a constructible set containing it contains a dense open with dense closed points since the base is Jacobson. The geometric generic point gives precisely the test of Theorem~\ref{precision}. In the forward direction choose $q$ so that $\ell^q$ annihilates the torsion image in $M_X$ and spread equations at each level. In the reverse direction $s_a\le q$ contradicts $s_a=a-v$ for $a-q>v$.
\end{proof}
In Theorem~\ref{spread} one can first scale a rational invariant. Indeed every rational invariant has an invariant integral multiple after choosing a lift and killing finite torsion. The density hypothesis is on pairs $(s,j)$. A graph can meet every fibre without being dense, so projecting to $S$ alone would not justify this argument. Compare the bounded-complexity lifting theorem of Br\"unjes and Serp\'e \cite[Theorem 3.7]{BS}. Here the bounds are on equations for odd-degree supports at each precision and may grow arbitrarily with precision.

\section{Uniform supports and one less codimension}
The following argument treats sums on the product, with separate bounds on their supports. For a different criterion involving the torsion exponent in cohomology with supports, see the companion paper \cite[\S4]{Long}. We give the full argument here.

\begin{lemma}\label{compact}
Fix $X/k$, $L$, $i,c$ and $h$ as in Theorem~\ref{generic}, with $h$ a nonnegative integer. There is a single closed set $D\subset X$ of codimension at least $c$ such that
\[
 K_Z^i(X,R_a)\subseteq K_D^i(X,R_a)
\]
for all $a\ge1$ and all reduced $Z\subset X$ of codimension at least $c$ and total degree at most $h$. Here the extra argument specifies the coefficients. One may take $D$ to be a finite union of such $Z$.
\end{lemma}
\begin{proof}
For $c=0$ the choice $D=X$ suffices for the inclusion. To get the finite union assertion in every case, first put all the supports in one finite type family. A proper reduced closed set of total degree at most $h$ in projective space is defined set-theoretically by forms of degree at most $\max(1,h)$. Indeed for a point outside an integral component of dimension $m$, project to $\mathbf P^{m+1}$ from a general centre whose span with the point misses the component. The restriction to the component is finite by ampleness. Its image is a hypersurface of degree at most the component degree missing the projected point. Use the identity for a hypersurface, multiply the separating forms over components, and use a constant for the empty set. The whole ambient projective space can be added separately. As in Corollary~\ref{dense}, take the space of bounded tuples of equations and the open locus where their common zero set on $X$ has codimension at least $c$. We do not require every tuple to define a set of degree at most $h$.

Let $f:V\to S$ be the open complement in this constant family over the parameter space. Stratify $S$ into finitely many connected locally closed pieces so that all $R^jf_!R_1$ are finite locally constant on each piece. This uses constructibility, the uniform cohomological dimension bound and base change for compact supports \cite[Exp.~XIV and XVII]{SGA4}. The same pieces work for every $a$. Indeed the long exact sequence for
\[
 0\to R_1\xrightarrow{\ \ell^{a-1}\ }R_a\to R_{a-1}\to0
 \qquad(a>1)
\]
exhibits each new sheaf as an extension of a kernel by a cokernel of maps between finite locally constant sheaves, a category closed under these operations \cite{Stacks}.

We can assume $0\le i\le 2d$. For each $a$ extension by zero maps
\[
 R^{2d-i}f_!R_a(d)\longrightarrow H^{2d-i}(X,R_a(d))_S .
\]
On a connected piece the image is a locally constant subsheaf of a constant sheaf, hence gives the same subgroup at all geometric points. By duality its annihilator is precisely the restriction kernel in degree $i$ on the fibre, as in Corollary~\ref{dense}. Thus the entire sequence of kernels is constant on each piece. From each piece meeting the prescribed collection choose one member of that collection and take the union. Twists on $X$ can be trivialized throughout.
\end{proof}

In particular, if the reductions of a fixed integral class are supported in this family for unbounded $a$, then $D$ supports the class integrally. Indeed the restriction on $X\setminus D$ lies in every power of $\ell$ in a finitely generated $\Z$-module. Allowing varying multipliers gives a rational conclusion.

\begin{theorem}\label{finite}
Let $K$ be finite, $1\le r\le d$, and $b\in H^{2r}(X_{\bar K},\Z(r))^{G_K}$. Then $b\otimes1$ is algebraic over $K$ if and only if the following holds.

There is a fixed integer $h\ge0$ such that for pairs $0\le q<a$ with $a-q$ unbounded and some primitive $u_a\in H^1(E,R_a)$, one can write
\[
    (\ell^q b\bmod\ell^a)\otimes u_a=\sum_j \xi_{a,j}
       \quad\text{in } H^{2r+1}(X_\Omega\times E,R_a(r)).
\]
Here $E$ is the independent generic curve over $k=\bar K$ as in Theorem~\ref{generic}. Each term has a support $Z_{a,j}$ of codimension at least $r-1$ with $h(Z_{a,j})\le h$. Each sum is finite and its length is unrestricted.
\end{theorem}

\begin{proof}
If $b$ is rationally algebraic, clear denominators and kill any remaining integral torsion by a fixed power $\ell^q$. The union of the finitely many cycle supports times $E$ works with a single term at every $a>q$.

Conversely, choose a functional taking $u_a$ to one. Apply \eqref{bound} to each term with this same functional, without assuming that the term is pure or concentrated in elliptic degree one. Lemma~\ref{compact} gives one $D$ of codimension at least $r-1$ supporting the contracted sums for every successful pair. Put $P=H^{2r}(X_{\bar K}\setminus D,\Z(r))$. The coefficient sequence implies
\[
        \ell^q b|_{X_{\bar K}\setminus D}\in \ell^a P.
\]
In the free quotient of $P$ the restriction of $b$ is divisible by $\ell^{a-q}$ for unbounded $a-q$, so it vanishes there. Thus the rational image of $b$ belongs to $N^{r-1}$. This part uses only the geometry of the supports.

For the last step compare Pham \cite[Theorem 1.4]{Pham}. Over a finite extension, finitely many proper pushforwards from smooth projective varieties of dimension $d-r+1$ realize $N^{r-1}H^{2r}(X_{\bar K},\Q(r))$ as a quotient of a sum of $H^2(1)$ by \cite[Lemma 2.5]{SS}. On each source, after a further finite extension, divisor classes are fixed and form a nondegenerate subspace for the pairing obtained by inserting an ample class to the power $\dim Y-2$, by the divisor Hodge index theorem (for curves $H^2(1)$ is already algebraic). Take the ample classes defined over the enlarged field. The orthogonal complement is Frobenius stable and has no eigenvalue one by the divisor theorem of OpenAI \cite[Main Theorem]{OAI}, applied over the enlarged finite field. Hence every fixed vector in the quotient lifts from the divisor summands, since the complementary quotient still has no eigenvalue one. Push forward the divisors and average to $K$.
\end{proof}

The special case of one term and a fixed $q$ asks only for a uniform bound on the generic fibre degree. With several terms the separate support condition matters. A bound on the degrees of the components of a union does not by itself give a decomposition of a class supported on that union.

\subsection{An integral obstruction}
For each $\ell$, Kameko \cite[Theorem 1.1]{Kam} gives a smooth projective variety over a finite field and a potential Tate class in degree four modulo torsion outside the integral cycle image. After finite extension take an invariant integral lift $b$ since the possible lifts form a finite set by finiteness of the torsion subgroup. Over the function field of an auxiliary modular curve as above, $b$ remains invariant. For every primitive integral $u$ the copy $b\otimes u$ fails coniveau two, since for some $a$ the image of $b$ in $M_X/\ell^aM_X$ is nonzero. Even adding torsion cannot help. Indeed apply \eqref{bound} directly to a putative supported class $b\otimes u+\tau$, with $\tau$ torsion, using a functional taking $u$ to one. The result would put $b$ plus torsion in $N^2H^4$. The purity argument of Theorem~\ref{precision} applies integrally as well, by passing to limits for this fixed support. This contradicts the choice modulo torsion. The example alone gives no nonzero free component in $M_X$.

\subsection{Scope of the criteria}
For a class with invariant rational image one would need to exclude the second alternative of Theorem~\ref{precision}. Equivalently one needs the supports of Corollary~\ref{dense} for arbitrarily large residual precisions $a-b_a$. The degree estimate recovers supports once they exist. Their general existence in this criterion is equivalent to rational Tate and remains open here.

\section{One support for every contraction}

The functional in Theorem~\ref{generic} was chosen before the support on $X$. We now reverse the quantifiers. Fix a model $E_0/k(t)$ of invariant $t$ and an identification with $E$ over $\Omega$. This gives an action of $G_0=\operatorname{Aut}(\Omega/k(t))$ on geometric closed sets in $Y$. Write $m=|G_0 Z|$.

\begin{theorem}\label{one}
For $Z$ as in Theorem~\ref{generic} there exist a single reduced closed set $D_*\subseteq X$ of codimension at least $c$ and degree at most $h(Z)$ and an integer $A\ge1$ with $A^2\le m$ such that
\[
 A\,C_\varphi K_Z^{i+1}(Y)\subseteq K_{D_*}^i(X)
\]
simultaneously for all $i$, all invertible primes $\ell$, all three types of coefficients and all $\varphi$. With rational coefficients the multiplier can be omitted. It can also be omitted with all coefficients when $m=1$.
\end{theorem}

\begin{proof}
We first check simultaneous monodromy. In symplectic bases the image of $G_0$ on the product of the integral first cohomologies is
\[
 \prod_{\ell\ \mathrm{invertible\ in}\ k}\mathrm{SL}_2(\mathbf Z_\ell).
\]
Indeed $k$ contains the roots of unity of all relevant orders. For $N\ge3$ invertible in $k$, the modular curve of full level $N$ with fixed pairing is geometrically integral by \cite[Corollary 10.9.2]{KM} and smoothness. Thus $G_0$ acts transitively on the geometric points of its generic fibre over the $j$-line. These are the symplectic bases of $E_0[N]$ modulo simultaneous sign, since the automorphisms fixing the origin are exactly $\{\pm1\}$ for transcendental $j$, also in characteristics two and three \cite[III.10.1 and Appendix A, Proposition 1.2]{SilA}. Hence the image on torsion times $\{\pm I\}$ is $\mathrm{SL}_2(\mathbf Z/N)$. The image contains one of the two signs of $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$, whose square is $-I$. This removes the sign ambiguity. Dualizing gives the cohomology assertion at level $N$. Level two follows by reduction from level four when relevant. The Chinese remainder theorem and compactness give the product assertion.

Let $H$ be the stabilizer of $Z$, of index $m$. For each $\ell$ let $a_\ell$ be the largest $a\ge0$ such that every element of $H$ acts by a scalar modulo $\ell^a$, with $a=0$ vacuous. To see finiteness and control their product, for $q=\ell^a$, $a>0$, set
\[
 J(q)=\frac{|\mathrm{SL}_2(\mathbf Z/q)|}{|\{u\in\mathbf Z/q:u^2=1\}|}.
\]
For any finite selection of distinct primes and positive exponents at which the scalar condition holds, the product of these indices divides $m$. Indeed $H$ is contained in the inverse image of the product of the scalar subgroups and the map to the product of the finite groups is onto. Counting primitive first columns and their $q$ completions gives numerator $q^3(1-\ell^{-2})$. The denominator is two at odd primes, and one, two or four at $2$ according as $a=1$, $a=2$ or $a\ge3$, by factoring $u^2-1$. Thus $J(q)>q^2$ in every case. The maxima exist, only finitely many are positive, and
\begin{equation}\label{index}
 A=\prod_\ell\ell^{a_\ell},\qquad
 \prod_{a_\ell>0}J(\ell^{a_\ell})\mid m,\qquad A^2\le m.
\end{equation}

Assume $Z$ nonempty. Choose one trait and one good node for the entire $G_0$-orbit as in Section~\ref{monodromy}, now starting over $k(t)$ with $E_0$. This choice is independent of $\ell$. Write $\rho_\ell$ for the primitive row of Lemma~\ref{node} at that node. For each $\ell$ take $h_\ell\in H$ nonscalar modulo $\ell^{a_\ell+1}$. Some row $L_\ell$ among $(1,0),(0,1),(1,1)$ satisfies
\[
 v_\ell\det\begin{pmatrix}L_\ell\\ L_\ell h_\ell\end{pmatrix}=a_\ell.
\]
Indeed divisibility by $\ell^{a_\ell}$ is automatic. Divisibility by the next power for all three rows would first force both off-diagonal entries to vanish and then the diagonal entries to agree modulo that power.

By product monodromy choose one $g\in G_0$ with $\rho_\ell g=L_\ell$ at every prime. Take $D_*$ to be the reduced slice for $gZ$. For any supported class $\xi$, both $g\xi$ and $gh_\ell\xi$ are supported on this same conjugate. By Lemma~\ref{node}, contraction of $\xi$ against either $L_\ell$ or $L_\ell h_\ell$ is therefore supported on $D_*$. The adjugate identity puts $\ell^{a_\ell}$ times every integral row in their span. Reduce this identity for finite coefficients or invert the matrix for rational coefficients. Lemma~\ref{avoid} supplies the geometric bounds. For empty $Z$ take $D_*=\varnothing$ and $A=1$.
\end{proof}

For example, \eqref{index} gives $A=1$ for every orbit of size less than six. The multiplier in \eqref{index} measures the loss in spanning rows by this method. It need not be minimal among all choices of support.

\paragraph{Preparation.}
OpenAI's ChatGPT assisted with developing the proofs, drafting, literature searches and separate adversarial reviews. Python was used to test the finite calculations. Author ORCID \href{https://orcid.org/0009-0002-7614-381X}{0009-0002-7614-381X}.

\end{document}